\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[a4paper,textwidth=150mm,textheight=236mm,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{graphicx,booktabs,array,enumitem,xcolor,xurl}
\usepackage[hidelinks,unicode,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Internal Lattice Closures and Sharp Complexity Obstructions in Arithmetic Specialization},pdfauthor={Chunqing Liu, Chuyu Liu},pdfdisplaydoctitle=true}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{convention}[theorem]{Convention}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\len}{len}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\Subq}{Subq}
\newcommand{\R}{\mathcal R}
\newcommand{\m}{\mathfrak m}
\newcommand{\D}{\mathscr D}
\newcommand{\Y}{\widehat Y}
\newcommand{\one}{\mathbf 1}
\newcommand{\Int}{\int_{\!*}}
\newcommand{\lat}{d_{\mathrm{lat}}}
\newcommand{\AI}{\cite{AI}}
\allowdisplaybreaks[2]
\setlist{leftmargin=*,topsep=5pt,itemsep=3pt,parsep=0pt}
\title[Internal lattice closures in arithmetic specialization]{Internal Lattice Closures and Sharp Complexity Obstructions in Arithmetic Specialization}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{January 4, 2027}

\thanks{\copyright\ 2027 Chunqing Liu and Chuyu Liu. This work is licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\begin{document}
\begin{abstract}
We determine the internal meet and join closure of the local arithmetic lattices obtained by varying one marked embedding in Arithmetic Interpolation I. At a fixed active place, in either original arithmetic pack and at the original micro precision, every admissible rounded Lipschitz profile with controlled internal complexity has a canonical realization inside a single flat quotient. This realization reverses order, takes profile maxima to actual intersections and minima to actual sums, and identifies lattice distance with an integrated profile difference. We give two proofs, using respectively original upper and lower witnesses and localization by disjoint slope types. In the auxiliary pack the closure is strictly larger than the original divisor image in the fixed-background slice. Alternating windows give an exact, attained complexity bound for approximation by profiles with a prescribed number of support intervals. Finally, for an allowed internal family of single steps with a common exterior background and starting multiplicity, we identify the isomorphism classes of all common equivariant flat subquotients and their attained maximal length. The constructions retain the original markings, uniform internal bounds and precision.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}
A specialization theorem for one divisor does not by itself determine the intersection of two specialized lattices. Knowledge of individual quotient lengths leaves their common position inside the initial lattice undetermined. Arithmetic Interpolation I establishes local length and slope statements for a large class of divisors, while leaving comparison of incomparable divisors at micro precision open \cite[\S17.8]{AI}. We study the slice in which the divisor varies at one fixed marked embedding and all other embeddings have a common, possibly nonzero, background.

The main issue is the range of actual internal operations. Original extended divisors have formula and piece counts in a control ring \(\R_1\). The auxiliary local pack allows the larger counts in \(\R_2\). A controlled family of original local objects can therefore be assembled locally although its full list need not be an original root-side recipe. We determine this closure and show that the distinction is detected by positive distance at the specified precision.

Fix the data of Section~\ref{sec:setting}, an embedding \(\sigma\), and an original background \(b\) vanishing at \(\sigma\). Set \(K_0=m/100\), \(M=m/20\), and \(\alpha=x^{-2}\). The class \(\D_j(b)\) consists of internal integer step profiles with values in \([0,K_0]\) and piece count in \(\R_j\), whose \(\sigma\)-component is the ceiling of a nonnegative internal \(M\)-Lipschitz function of \(z=1/u\) vanishing outside \((\alpha,1)\). The other components equal \(b\). Thus \(\D_1(b)\) is the original extended slice.

Theorem~\ref{thm:closure} gives a unique antitone extension \(q\mapsto\Y_q\) of the original specialization. For every nonempty allowed internal family with uniform bounds,
\begin{equation}\label{eq:intro-closure}
 \bigcap_i\Y_{q_i}=\Y_{\max_iq_i},\qquad
 \sum_i\Y_{q_i}=\Y_{\min_iq_i}.
\end{equation}
Its image is the internal closure of the original slice. On profiles modulo zero integrated distance at the original precision, it is an order-reversing lattice isomorphism, with
\begin{equation}\label{eq:intro-distance}
 \lat(\Y_q,\Y_r)=h\sum_\rho\int_0^\infty
            |q(\rho,u)-r(\rho,u)|\,d\log u.
\end{equation}
Theorem~\ref{thm:sharp} gives a sharp obstruction in the auxiliary pack. Put \(r=\lfloor t_2\rfloor\), \(\delta=\log 2/(2r)\), and let \(w\) indicate the odd members of the partition of \((1,2)\) into \(2r\) equal logarithmic windows. Its lattice \(K_w\) is both an internal intersection of original one-window lattices and an internal sum each of whose summands is associated with at most two windows. For candidates in \(\D_2(0)\) with at most \(s\) positive support intervals after truncation by \(\one_{(1,2)}\), the attained minimum is
\begin{equation}\label{eq:intro-sharp}
 \min_g\lat(K_w,\Y_g)=h(r-s)\delta,\qquad 0\le s\le r.
\end{equation}
Every original extended candidate has distance greater than \(h\log 2/3\). The correction \(s\delta\) cannot be removed at auxiliary micro precision. Finally, Theorem~\ref{thm:capacity} identifies the common subquotients of an allowed internal family of original single steps with common exterior background and starting multiplicity. They are precisely the subquotients of the canonical piece on the intersection \(J\) of the open windows, with attained maximal length \(h\int_Jd\log u\).

\subsection{Methods and antecedents}
The first closure proof sandwiches a desired lattice between a sum of original upper-witness lattices and an intersection of original lower-witness lattices. A common prefix flag makes their graded pieces simultaneously full or zero. The second uses disjoint slope types: original leaves form a chain at each type, and the explicit internal supremum and infimum assertion of \cite[Proposition 13.6]{AI} evaluates bounded-depth expressions. Neither proof assumes that specialization preserves intersections or that associated grading preserves arbitrary meets.

The flat category, continuation of scalars, slope separation, type localization, rounded lower cones and specialization belong to \AI. The same-embedding binary comparison is a prerequisite, proved in Section~\ref{sec:binary} as a common foundation for both structural arguments. The structural results concern the larger local closure, its exact arithmetic realization, and the sharp boundary imposed by original formula complexity.

Abstract lattice completion and valuation distances have classical precedents \cite[Chapter IV, \S7; Chapter V, \S7]{Birkhoff}. Serre quotients supply exact categorical localization \cite[Tag 02MS]{Stacks}. Maszczyk \cite[Theorem 2 and Corollary 5]{Maszczyk} proves vanishing in positive cohomological degrees and a generalized Chinese remainder theorem for finite families in a distributive lattice of subgroups of a common abelian group. These results do not identify the image of the specified arithmetic specialization or justify larger internal counts. We establish those realization and count statements explicitly; no higher cohomological assertion is needed. Related finite optimization over disjoint intervals is studied by \cite{Csuros}; our sharp bound uses the elementary alternating-profile estimate together with the realization in the original arithmetic system. Common subquotients also occur in erosion-neighborhood comparisons of persistence modules \cite[\S3]{Bjerkevik}. Here we identify the full class of common equivariant flat subquotients of specified same-level pieces, without invoking a persistence-module decomposition theorem.

In related work \cite[Corollary~4.5]{LiuLiuFold}, we obtain the same binary local comparison at one embedding from the all-width Frobenius-folding criterion; its Lemma~3.1 and Theorem~3.2 use related separation and marked-quotient-column arguments. Here we retain an independent proof in Section~\ref{sec:binary} and determine the larger controlled internal closure, its sharp representation obstruction, and the common subquotients of equal-level steps. The results below do not use that paper as an input.

\section{Fixed data and categorical conventions}\label{sec:setting}
\subsection{The marked local system}
We use the fixed version of \AI. Let \(x\) be its positive infinite parameter. Set
\begin{equation}\label{eq:scales}
 \Lambda=\log x,\qquad t_a=\exp(\Lambda^a),\qquad
 \R_a=\poly(t_a),\qquad \m_a=\operatorname{Jac}(\R_a).
\end{equation}
A polynomial bound allows any standard exponent. Here \(\operatorname{Jac}\) denotes the Jacobson radical. The convex ring \(\R_a\) has a unique maximal ideal consisting of elements smaller in absolute value than \(t_a^{-c}\) for every standard \(c>0\). The moderate ring is \(\R_6\). Fix one original pack, with \(j=1\) or \(j=2\), and put
\begin{equation}\label{eq:precision}
 R=\R_j,\quad \m=\m_j,\quad \eta=t_{j+1/2}^{-1},\quad
 \Bbbk=R/\m,\quad h>0,\quad h/\eta\in R_{>0}^{\times}.
\end{equation}
The source fixes an ordinary finite Galois extension \(K/\mathbb Q\), of degree \(\kappa\), and an ordinary odd prime \(q_*\) splitting completely in \(K\). Its multiplicity parameter is \(m=1000q_*^2\lfloor\sqrt x\rfloor\), and \(\Delta=t_{10}\). With its chosen cyclotomic prime \(l_0\), one has \(E=K(\zeta_{l_0})\), \(d=l_0-1\), and \(d_E=l_0|\operatorname{Disc}K|\). The construction gives \(d\kappa,\log N\in\R_1\), so the height and label bounds used below are controlled in either pack \cite[\S9.1]{AI}.

An element of \(R\) is controlled, an element of \(\m\) is tiny, and a positive element of \(R\) with inverse in \(R\) is controlled-positive. The error group is always \(\eta\m\). Length comparisons are understood in the ordered residue field \(\Bbbk\) after division by \(\eta\).

Choose one active place, the original conductor \(N\), layer zero, initial lattice, markings, local systems, parameters and transfers once as in \cite[\S17.1]{AI}. Its underlying prime satisfies \(p\le2x\), \(p\nmid d_EN\), \(v(p)=\eta\), and \(p^f\ge\Delta^{10}\), where \(f\) is the residue degree of \(E\) at this place. The coefficient field \(E\), coefficient ring \(O\) and marked embeddings are the original ones; write \(d\kappa=[E:\mathbb Q]\) as in that source. A common bulk clip can be taken at starting point \(1/4\) in initial width one. Write \(X\) for its initial lattice and \(Y_g\) for the original bulk specialization of \(g\). Independence of the allowed clip position and recipe is part of \cite[Theorem 17.1]{AI}.

\begin{convention}\label{conv:actual}
Equality of lattices means mutual inclusion on the given label in the original persistence category at precision \(\eta\m\). It is stronger than abstract isomorphism of quotient objects, and does not mean literal equality of all fine-precision representatives. Subobjects, subquotients and lengths in our arguments belong to the abelian category of flats equivariant for the original small coefficients in \(O\). Slope bounds are tested on all equivariant persistence subquotients, as required by the source.
\end{convention}

\subsection{Internal operations}
Internal means represented by sequence data in the fixed ultraproduct convention of \cite[\S6.1]{AI}. An internal family is supplied with internal representatives of lattices and lifted graphs, with uniform bounds on caps and logarithmic label sizes. An internal nonnegative count is allowed at our precision exactly when it belongs to \(R\). Such counts are moderate and preserve \(\eta\m\). Conversely, a positive moderate integer \(n\notin R\) has \(1/n\in\m\), whereas \(n(\eta/n)=\eta\notin\eta\m\). Nonmoderate counts are excluded already. Finite sums and products of allowed counts remain allowed. These are the conventions of \cite[\S6.4 and \S9.1]{AI}.

We use the following original categorical results. Flats form a full abelian subcategory closed under kernels, cokernels, extensions and allowed internal direct sums; length is additive and strictly positive on nonzero flats \cite[Theorem 6.12; \S9.4]{AI}. Internal direct sums are exact and have product and coproduct properties for internal families of maps \cite[Proposition 6.7]{AI}. Thus for flat subobjects \(A_i\subset P\), the actual operations are
\begin{equation}\label{eq:actual-operations}
 \sum_iA_i=\im\left(\bigoplus_iA_i\longrightarrow P\right),\qquad
 \bigcap_iA_i=\ker\left(P\longrightarrow\bigoplus_iP/A_i\right).
\end{equation}
An internal flag must be nested for every comparable pair of indices. Lengths telescope along it. Consecutive inclusions in an internal list of flat subobjects imply the endpoint inclusion \cite[Corollary 6.13]{AI}; this uses representatives at a fixed buffer and summation of errors, not induction on an external arrow test. Disjoint graded pieces imply disjoint objects when the product of the flag counts is allowed \cite[Lemma 13.5]{AI}. Localization by an internal list of disjoint types has additive type lengths and the internal supremum and infimum property \cite[Proposition 13.6]{AI}.

Formula~\eqref{eq:actual-operations} is applied inside a known common flat quotient. Flatness of arbitrary persistence subobjects is not asserted. The subobject correspondence on the fixed label lifts these operations to intermediate lattices. The resulting lattice equalities retain the larger coefficient equivariance of \cite[Theorem 17.1]{AI}; only small coefficient equivariance is needed for separation.

\subsection{Original divisors and steps}
Put \(K_0=m/100\), \(M=m/20\), and \(\alpha=x^{-2}\); the first is an internal integer. Original divisors are integer step functions on the marked embeddings and \(u>0\), taking values in \([0,K_0]\), vanishing outside \((1,x^2)\), and having piece count in \(\R_1\). Values at endpoints are disregarded. A basic divisor is zero off a chosen embedding set and on that set has the formula
\begin{equation}\label{eq:basic}
 g(\rho,u)=\left\lceil\left[\min_a(A_a+e_a/u)\right]_+\right\rceil,
 \quad |A_a|\le M,\quad \tfrac14\le|e_a|\le M,
 \quad \min_a e_a<0.
\end{equation}
The minimum list is nonempty and ordinarily finite. The ordinary class consists of ordinarily finite maxima of basic divisors, including the empty maximum zero. Extended divisors allow both lists to have counts in \(\R_1\). All family statements include uniform bounds. By \cite[Proposition 16.3]{AI}, extended divisors are exactly the original divisors which, at each embedding in the coordinate \(z=1/u\), are ceilings of an internal family of nonnegative \(M\)-Lipschitz functions vanishing outside \((\alpha,1)\). No stricter topological support condition is imposed. Throughout, an original admissible input means an ordinary finite maximum or an extended divisor, rather than an arbitrary integer step divisor.

For internal step functions define
\begin{equation}\label{eq:integral}
 \Int v:=\sum_\rho\int_0^\infty v(\rho,u)\,d\log u,
 \qquad \deg g=\Int g,\qquad \mu((a,c))=\log(c/a).
\end{equation}
These integrals are internal finite sums. The input from \cite[Theorem 17.1 and Corollary 17.9]{AI} is \(Y_0=X\), antitonicity, flatness of \(X/Y_g\), and \(\len(X/Y_g)=h\deg g\). A single step raises a constant multiplicity by one on one open interval at one embedding, changing nothing elsewhere. Its actual quotient is flat of length \(h\mu(I)\). Prefixes and arbitrary internal cuts are permitted by \cite[Lemma 16.2]{AI}.

For a step on \(I=(u_1,u_2)\), the slope assertion is, on every small-coefficient equivariant persistence subquotient \(D\),
\begin{equation}\label{eq:source-slopes}
 \tau^{r u_2}D\subseteq\alpha_r D\subseteq\tau^{r u_1}D
 \qquad(r\ge0,\ r/\eta\text{ controlled}).
\end{equation}
Here \(\alpha_r\) is the continued action of a multiplier of valuation \(r\); this is \cite[equation (17.3)]{AI}. Two equivariant flats are disjoint if they have no isomorphic nonzero equivariant flat subquotients. This use of flat subquotients in disjointness does not restrict the persistence subquotients tested in \eqref{eq:source-slopes}.

\section{Same-embedding comparison as a foundation}\label{sec:binary}
\begin{lemma}\label{lem:admissibility}
The ordinary class is closed under binary maximum and minimum. The extended class has the same closure. A nonempty internal family of original inputs, with count and uniform formula and piece bounds in \(\R_1\), has extended maximum and minimum. All prefixes at a fixed cut have formula bounds independent of the total number of cuts.
\end{lemma}
\begin{proof}
Maxima concatenate outer lists. For two basic terms, their minimum uses the intersection of their embedding sets and the concatenation of their inner minimum lists. The coefficient restrictions are unchanged; a negative slope remains; support and height are bounded by each input. Distributivity of numerical minimum over maximum then gives binary closure, with ordinary finite bounds or bounds in \(\R_1\), respectively. For an internal family, do not expand an internal product of lists. Instead take maximum or minimum of its internal Lipschitz lifts. The result is still nonnegative, \(M\)-Lipschitz and zero off \((\alpha,1)\). Ceiling commutes with these internally attained extrema. The union of all endpoints has count in \(\R_1\), so the characterization in Proposition 16.3 of \AI{} applies.

For a prefix, split each basic embedding set into the part before the cutting embedding, that embedding, and the part after it. A cap at integer \(k\) is obtained by adjoining \(k-1+1/3+1/(3u)\) to its minimum list. At a cut \(u_0\) in request \(k\), adjoin \(k-1+(1/u-1/u_0)/2\). These give the desired ceilings on \(u>1\), satisfy the coefficient bounds and preserve the original negative slope. For an input with outer length \(B\) and inner length at most \(D\), each prefix has outer length at most \(3B\) and inner length at most \(D+1\). The formula is built directly at the cut, without recursive accumulation. This is the construction of \cite[Lemma 16.2]{AI}.
\end{proof}

\begin{lemma}[Separation including contact]\label{lem:separation}
Two actual original single-step quotients at the same embedding, with disjoint open slope intervals, are disjoint in equivariant flats. Their base divisors and starting multiplicities may differ. Their respective unchanged backgrounds may also differ.
\end{lemma}
\begin{proof}
We first verify the scalar comparison required by slope separation. The presentations in \cite[\S17.6 and equation (17.14)]{AI} realize each piece, up to recentering, as a subquotient of a local excitation at \(\sigma\) and conductor \(N\). The prescribed parameter has valuation \(\eta/(p-1)+\sqrt\eta\). The integral embedding basis and its inverse at this good place give a common margin \(\sqrt\eta/2\) for Theorem 11.2 of \AI. Its reciprocal is moderate; it need not belong to \(R\). Internal cuts do not change this parameter.

The fine path representatives are chosen admissibly for all shears before specialization, as in \cite[\S10 and \S17.6]{AI}. Taking their product permits different base lattices: each monodromy acts on its own direct-sum component. Lemma 10.2 and the proof of Lemma 11.1 of \AI\ allow the edge map to be restricted to an equivariant source subobject coupling different summands, using a common admissible grading. The naturality argument of Theorem 11.2 lifts the graph of an equivariant morphism to this direct sum. Thus isomorphic subquotients from the two presentations have the same valuation-ring action, including recentering shifts. Both presentations lie in row (iii) of that theorem at the same marked embedding.

A recentered piece has caps \([0,h]\), is killed by \(\tau^h\), and has a label of logarithmic size \(L=d\kappa\log N\in\R_1\subset R\). These properties pass to subquotients. It has the slope bounds of Theorem 17.1 on every equivariant persistence subquotient, in particular throughout \(0\le v\le\eta\). The bounded-scale and naturality hypotheses of \cite[Theorem 13.4(1)]{AI} are therefore satisfied for different bases.

Write the two intervals as \((a,c)\) and \((d,e)\), with \(c\le d\). If \(\bar c<\bar d\) in \(\Bbbk\), the cited separation theorem applies. If \(\bar c=\bar d\) and \(e-d\in\m\), the second piece has zero length because \(\log(e/d)\le(e-d)/d\), so it is zero. Otherwise suppose a common flat subquotient \(D\) is nonzero, and set \(\ell=\overline{\len(D)/\eta}>0\), \(H=\overline{h/\eta}>0\). Choose an internal representative \(\epsilon\) of
\begin{equation}\label{eq:epsilon}
 \varepsilon_* =\tfrac12\min\{1,\overline{e-d},\ell/(1+H)\}>0.
\end{equation}
Then \(0<\epsilon<e-d\) and \(\epsilon^{-1}\in R\). If the second step is \(f_0\to f_1\), take the prefix of \(f_1\) at the new request and cut \(d+\epsilon\), and its maximum with \(f_0\). This legal divisor \(f_\epsilon\) adds the request only on \((d,d+\epsilon)\). Writing \(Z_i=Y_{f_i}\), we obtain an actual exact sequence
\begin{equation}\label{eq:cut-sequence}
 0\longrightarrow Z_\epsilon/Z_1\longrightarrow Z_0/Z_1
       \longrightarrow Z_0/Z_\epsilon\longrightarrow0.
\end{equation}
The high interval is a subobject, and the short low interval is a quotient. If \(D=U/V\) is its presentation as a subquotient of \(Z_0/Z_1\), the induced high part is \(((U\cap(Z_\epsilon/Z_1))+V)/V\). It is a subquotient of the high piece and of the first step, hence zero by the strict gap at \(d+\epsilon\). The remaining quotient is a subquotient of the short piece, so
\begin{equation}\label{eq:contact-bound}
 0<\ell\le H\overline{\log(1+\epsilon/d)}
       \le H\varepsilon_*/\bar d\le H\varepsilon_*<\ell,
\end{equation}
a contradiction. This includes contact and tiny positive gaps. The cut depends on a single hypothetical common subquotient; no internal choice over an external collection of subquotients and no limit of morphisms is used. The root-side endpoint argument in \cite[\S15]{AI} is the antecedent for this shortening step.
\end{proof}

\begin{lemma}\label{lem:overlap}
A common equivariant flat subquotient of two same-embedding steps on \(I\) and \(J\) is a subquotient of each step cut to \(I\cap J\), when this intersection is nonempty. Its length is at most \(h\mu(I\cap J)\); an empty intersection gives zero.
\end{lemma}
\begin{proof}
Cut either step at the two endpoints of the overlap, using at most three pieces. Induce this flag on the common subquotient. The exterior pieces are disjoint from the entire other step by Lemma~\ref{lem:separation}, so the induced exterior grades vanish. Only the overlap grade remains. Repeat with the two roles interchanged.
\end{proof}

\begin{proposition}[Binary comparison]\label{prop:binary}
For original allowed divisors \(g,f\) differing only at \(\sigma\),
\begin{align}
 Y_g\cap Y_f&=Y_{g\vee f},&Y_g+Y_f&=Y_{g\wedge f},\label{eq:binary}\\
 \len((Y_g+Y_f)/Y_f)&=h\Int(f-g)_+.\label{eq:binary-length}
\end{align}
\end{proposition}
\begin{proof}
Let \(A=Y_g\), \(B=Y_f\), \(C=Y_{g\vee f}\). Antitonicity gives only \(C\subset A\cap B\). The objects \(A/C\) and \(B/C\) are kernels between the known flats \(X/C\), \(X/A\), \(X/B\). The natural map \(A/C\to X/B\) therefore yields
\begin{align}
 0\longrightarrow D:=(A\cap B)/C\longrightarrow A/C
       \longrightarrow(A+B)/B\longrightarrow0,\label{eq:defect-sequence}\\
 \len((A+B)/B)=h\Int(f-g)_+-\len D.\label{eq:defect}
\end{align}
In particular \(D\) is a flat subobject of both \(A/C\) and \(B/C\).

Put \(w=g\vee f\) and refine its request table by every constancy endpoint of \(g,f\) at every embedding. Order the requests \((k,\rho,I)\) first by \(k\), then by the fixed embedding order, then by increasing \(u\). Include precisely \(1\le k\le w_I\). Let \(P_i\) count the first \(i\) requests and put
\begin{equation}\label{eq:two-flags}
 G_i=g\vee P_i,\qquad F_i=f\vee P_i,
 \qquad P_0=0,\quad P_n=w.
\end{equation}
All comparable-index inclusions follow directly from containment of prefix request sets. At request \((k,\rho,I)\), the first branch changes exactly when \(g_I<k\), which forces \(f_I\ge k>g_I\). The second changes exactly when \(f_I<k\), forcing the opposite inequality. A change is a genuine single step from \(k-1\) to \(k\). There is no change off \(\sigma\); across the two branches every pair of changed open intervals is disjoint. Retain all zero steps, without testing externally whether an object vanishes.

If each embedding has at most \(E_0\) refined intervals, then \(n\le K_0d\kappa E_0\in\R_1\) and \((n+1)^2\in R\). Lemma~\ref{lem:admissibility} gives uniform formula bounds at every node. The original family theorem and the kernel construction in \(X/C\) give actual internal flat flags \(Y_{G_i}/C\), \(Y_{F_i}/C\). Their mixed graded pieces are disjoint by Lemma~\ref{lem:separation}. Lemma 13.5 and Corollary 6.13 of \AI{} apply with the allowed product count and give \(D=0\). This proves the intersection and directed length formulas. Finally, \(A+B\subseteq Y_{g\wedge f}\), and the actual inclusion \((A+B)/B\hookrightarrow Y_{g\wedge f}/B\) has equal-length ends by the formulas already proved. Its flat cokernel has zero length and is zero, proving the sum formula.
\end{proof}

\section{Profiles and original witnesses}\label{sec:witness}
\begin{definition}\label{def:profiles}
Fix an original extended background \(b\) with \(b(\sigma,-)=0\). The class \(\D_j(b)\) consists of internal profiles \(q\) equal to \(b\) away from \(\sigma\), whose \(\sigma\)-component is an integer step function with values in \([0,K_0]\), zero outside \((1,x^2)\), and with internal piece count in \(R\), such that
\begin{equation}\label{eq:profile-lift}
 q(\sigma,1/z)=\lceil\phi(z)\rceil,\qquad
 \phi\ge0,\quad \Lip(\phi)\le M,\quad
 \phi=0\text{ outside }(\alpha,1)\text{}.
\end{equation}
The lift is internal, and endpoints of step intervals are disregarded. A family in this class is supplied with internal profile data and a common piece bound in \(R\).
\end{definition}
For \(j=1\), this is exactly the original extended slice by Proposition 16.3 of \AI. For \(j=2\), Definition~\ref{def:profiles} is a numerical definition only; no original specialization recipe for the whole profile is assumed.

\begin{lemma}[A common original top]\label{lem:top}
Define \(T\) to equal \(b\) off \(\sigma\), and at \(\sigma\) put
\begin{equation}\label{eq:top}
 \phi_T(z)=\min\{K_0,M(z-\alpha)_+,M(1-z)_+\},\qquad
 T(\sigma,1/z)=\lceil\phi_T(z)\rceil.
\end{equation}
Then \(T\) is original extended, \(b\le q\le T\) for all \(q\in\D_j(b)\), and
\begin{equation}\label{eq:common-flat}
 P=Y_b/Y_T,\qquad A_d=Y_d/Y_T\subset P\quad(d\in\D_1(b))
\end{equation}
are actual equivariant flats.
\end{lemma}
\begin{proof}
Continuity and the endpoint conditions on a lift give \(\phi(z)\le M(z-\alpha)_+\) and \(\phi(z)\le M(1-z)_+\); also \(\phi\le K_0\). Thus \(q\le T\). The top lift has only a fixed number of affine pieces, and its ceiling has \(O(K_0+1)\) pieces, a bound in \(\R_1\). The original characterization applies. The displayed objects are the kernels of the maps from the known flat \(X/Y_T\) to \(X/Y_b\) and \(X/Y_d\).
\end{proof}

\begin{lemma}[Two-sided original witnesses]\label{lem:witness}
Let \(I=(a,c)\subset(\alpha,1)\) be a constancy interval of \(q(\sigma,1/z)\), of value \(k\), including \(k=0\). There are original extended profiles \(\ell_I,u_I\) with common background \(b\), uniform \(\R_1\) formula and piece bounds independent of the total piece count of \(q\), such that
\begin{equation}\label{eq:witness-order}
 \ell_I\le q\le u_I,\qquad
 \ell_I(\sigma,1/z)=q(\sigma,1/z)=u_I(\sigma,1/z)=k\quad(z\in I).
\end{equation}
\end{lemma}
\begin{proof}
For \(k>0\) use the lower cone from \cite[Proposition 16.3]{AI}:
\begin{equation}\label{eq:lower-witness}
 \phi_I^-(z)=
 \left[\min\left\{k-\tfrac12+\tfrac z4,\ 
           k-1+M(z-a),\ k-1+M(c-z)\right\}\right]_+.
\end{equation}
For \(k=0\), put \(\phi_I^-=0\). In both cases use the upper witness
\begin{equation}\label{eq:upper-witness}
 \phi_I^+(z)=\min\{\phi_T(z),\,k+M\dist(z,[a,c])\}.
\end{equation}
Their ceilings at \(\sigma\), with background \(b\), define \(\ell_I,u_I\). In particular the complete zero-piece lower witness is \(b\), not the zero profile at every embedding.

On \(I\), when \(k>0\), all three lower terms exceed \(k-1\), while the first is less than \(k\), since \(0<z<1\). Hence the lower ceiling is \(k\). For any chosen lift \(\phi\) of \(q\), continuity gives \(\phi(a),\phi(c)\ge k-1\). If \(z\le a\), the second lower term is at most \(\phi(z)\) by the Lipschitz bound; if \(z\ge c\), the third is at most \(\phi(z)\). Thus the lower ceiling is bounded by \(q\) everywhere and vanishes outside the permitted interval. It is unnecessary, and generally incorrect, to demand \(\phi_I^-\le\phi\) inside \(I\); the rounded values there agree.

The slopes in \eqref{eq:lower-witness} are \(1/4,M,-M\). Their intercepts satisfy the original bounds. For the only nontrivial upper bound, \(\phi(c)\ge k-1\) and \(\phi(1)=0\) give \(k-1+Mc\le M\). The other intercepts have absolute value at most \(M\), since \(0<\alpha\le a<c\le1\) and \(k\le K_0\). The result is therefore an original basic divisor at \(\sigma\), of height at most \(k\).

For the upper witness, \(\phi\le k\) on \([a,c]\), so globally \(\phi(z)\le k+M\dist(z,[a,c])\). Together with \(\phi\le\phi_T\), this gives \(\phi\le\phi_I^+\), while \(\phi_I^+\le k\) on \(I\). Thus its ceiling equals \(k\) there and dominates \(q\) everywhere. Both functions are nonnegative and \(M\)-Lipschitz and vanish outside \((\alpha,1)\). Each has an ordinary bounded number of affine pieces and takes values in \([0,K_0]\); its ceiling has \(O(K_0+1)\) pieces. Apply Proposition 16.3 of \AI\ separately to the upper witness to obtain a uniform original extended formula. It need not itself be a basic formula. The background adds a fixed uniform original bound. All constructions are internal.
\end{proof}

Taking the maximum of all lower lifts gives an internal lift of the profile itself, since ceiling commutes with this maximum and every nonzero constancy interval has an agreeing witness. Include the zero lower lift if necessary. Consequently families of profiles with internal interval data have uniformly internal choices of lifts, without an external choice of a lift at every index. Nonempty allowed maxima and minima of profiles remain in \(\D_j(b)\): the extrema of the lifts remain \(M\)-Lipschitz, and their ceilings are constant on each open cell of the common refinement cut out by the union of all input endpoints.

\section{Internal closure by two-sided witnesses}\label{sec:closure}
\begin{theorem}[Exact internal realization]\label{thm:closure}
There is a unique antitone extension \(q\mapsto\Y_q\), from \(\D_j(b)\) to actual intermediate lattices between \(Y_T\) and \(Y_b\), agreeing with \(Y_q\) on \(\D_1(b)\). Its quotient by \(Y_T\) is an equivariant flat subobject of \(P\). For every nonempty internal family with count in \(R\) and a uniform piece bound in \(R\),
\begin{equation}\label{eq:closure}
 \bigcap_i\Y_{q_i}=\Y_{\max_iq_i},\qquad
 \sum_i\Y_{q_i}=\Y_{\min_iq_i}.
\end{equation}
Every \(\Y_q\) is both one allowed internal intersection and one allowed internal sum of original lattices. The image is precisely the original slice's closure under these operations with the stated internal data and bounds. Moreover,
\begin{align}
 \len(X/\Y_q)&=h\Int q,\label{eq:single-length}\\
 \len((\Y_q+\Y_r)/\Y_r)&=h\Int(r-q)_+.\label{eq:directed}
\end{align}
\end{theorem}

\subsection{The actual prefix flag}
Choose a common internal refinement of the constancy intervals being considered, in the increasing \(u\)-coordinate. Use the requests of \(T\) only at \(\sigma\), retaining \(b\) elsewhere, to form
\begin{equation}\label{eq:top-flag}
 b=P_0\le P_1\le\cdots\le P_n=T,\qquad
 F_t=Y_{P_t}/Y_T,\qquad Q_t=F_{t-1}/F_t.
\end{equation}
Equivalently, take original prefixes of the top supported at \(\sigma\), and their maximum with \(b\). If the refined interval count is \(B\), then \(n\le K_0(B+1)\in R\). Each individual prefix is still original, by the cut-independent bound of Lemma~\ref{lem:admissibility}. The flags are nested for all comparable indices. A grade \(Q_t\) corresponds to a request \(k\) on an open interval \(J=(u_-,u_+)\); its length is \(h\mu(J)\). Its reciprocal interval is \((1/u_+,1/u_-)\), with the order reversed.

For a flat subobject \(A\subset P\), define the actual image
\begin{equation}\label{eq:graded-image}
 G_t(A)=(A\cap F_{t-1})/(A\cap F_t)\lhook\joinrel\longrightarrow Q_t.
\end{equation}
This construction is monotone in \(A\): both images are taken under \(F_{t-1}\to Q_t\). It is not assumed to commute with meets or joins. If \(d\) is original and constant on \(J\), Proposition~\ref{prop:binary} identifies this subquotient with \(Y_{d\vee P_{t-1}}/Y_{d\vee P_t}\). Consequently
\begin{equation}\label{eq:full-zero}
 G_t(A_d)=
 \begin{cases}
   Q_t,&d_J<k,\\
   0,&d_J\ge k.
 \end{cases}
\end{equation}
In the first case its known monomorphism into \(Q_t\) has equal-length source and target, so its flat cokernel is zero. In the second case the two divisors agree. If \(Q_t=0\), both descriptions coincide. Constancy is required only on the particular interval under examination.

\subsection{Construction and closure}
\begin{proof}[Proof of Theorem~\ref{thm:closure}]
For every constancy interval of \(q\), including zero intervals, take the witnesses of Lemma~\ref{lem:witness}. In the actual flat \(P\) form
\begin{equation}\label{eq:sandwich}
 S_q=\sum_I A_{u_I},\qquad H_q=\bigcap_I A_{\ell_I}.
\end{equation}
For every pair \(I,I'\), \(\ell_I\le q\le u_{I'}\). Original antitonicity gives \(A_{u_{I'}}\subseteq A_{\ell_I}\), hence \(S_q\subseteq H_q\). This inclusion is established before a lattice for \(q\) is defined.

Refine \eqref{eq:top-flag} by the intervals of \(q\). If its current reciprocal interval lies in \(I\) and \(q_J=k_0<k\), then the upper witness equals \(k_0\) there, and monotonicity of the actual graded images gives
\[
 Q_t=G_t(A_{u_I})\subseteq G_t(S_q)\subseteq G_t(H_q)\subseteq Q_t.
\]
If \(q_J=k_0\ge k\), the lower witness gives
\[
 G_t(S_q)\subseteq G_t(H_q)\subseteq G_t(A_{\ell_I})=0.
\]
Thus the two induced flags have the same lengths at every grade. Telescoping and strict positivity applied to the known inclusion give
\begin{equation}\label{eq:definition-Y}
 S_q=H_q=:A_q,\qquad \Y_q/Y_T=A_q.
\end{equation}
The subobject correspondence defines the actual intermediate lattice \(\Y_q\). Each family in \eqref{eq:sandwich} is nonempty; the zero profile is handled by the witness \(b\). All terms are original with uniform \(\R_1\) bounds. Their potentially larger list is used only in the local operations \eqref{eq:actual-operations}.

Any antitone extension agreeing with original lattices must lie between the two bounds in \eqref{eq:sandwich}, so it is unique. For original \(q\), its actual \(A_q\) already lies between those bounds. Two witness systems for the same profile satisfy the cross inequalities \(\ell_I\le q\le u_{J}^{\prime}\) and \(\ell_{J}^{\prime}\le q\le u_I\). They give \(S_q^{\prime}\subseteq H_q\) and \(S_q\subseteq H_q^{\prime}\), so the construction is unchanged by refining the partition or changing lifts or witnesses. If \(q\le r\), each lower witness for \(q\) is at most every upper witness for \(r\), giving \(S_r\subseteq H_q\). This proves antitonicity of the construction itself. Formula~\eqref{eq:full-zero} now holds for every new \(A_q\) by the same sandwich.

For an allowed internal family put \(v=\max_iq_i\), \(w=\min_iq_i\); both belong to \(\D_j(b)\). On the common endpoint flag, antitonicity gives
\[
 A_v\subseteq\bigcap_iA_{q_i},\qquad
 \sum_iA_{q_i}\subseteq A_w.
\]
At a grade \((k,J)\), if \(v_J<k\), the left lower bound already has full grade. Otherwise choose an index attaining the internal numerical maximum; its grade is zero, forcing the intersection grade to vanish. For the sum, if \(w_J\ge k\), the upper bound has zero grade. Otherwise an index attaining the minimum contributes the full grade. These choices concern an internal table of integers, not an external categorical order. Telescoping along the two known inclusions proves \eqref{eq:closure}.

Formula~\eqref{eq:full-zero} and telescoping yield \(\len(A_q)=h\Int(T-q)\). The flat quotient of \(X/Y_T\) by \(A_q\) is \(X/\Y_q\), proving \eqref{eq:single-length}. Finally
\[
 (\Y_q+\Y_r)/\Y_r\simeq\Y_q/\Y_{q\vee r},
\]
which gives \eqref{eq:directed} by subtraction in the actual exact sequence. Equation~\eqref{eq:sandwich} proves that every new lattice is a single-layer intersection and a single-layer sum of original ones. Conversely \eqref{eq:closure} gives closure of the image under every operation claimed.
\end{proof}

\subsection{Uniform bounds and the order quotient}
Here are explicit bounds for the constructions. If a profile family has \(n_0\in R\) members with at most \(B_0\in R\) intervals each, it uses at most \(n_0(B_0+1)\) witnesses of each sign. Choose a common \(\R_1\) formula and piece bound \(D_0\) for the original witnesses and \(T\), depending only on \(K_0\) and \(b\). Include the endpoints of the input profiles, of \(T\), and of the witnesses in the common refinement. Its size is at most a fixed multiple of \((n_0+1)(B_0+1)(D_0+2)\). Prefix flag lengths are at most \(K_0\) times this count plus the fixed background count. The squares and all fixed finite products of these numbers belong to \(R\). Labels of logarithmic size \(L\) acquire at most the corresponding allowed multiple of \(L\) under direct sums. The original family theorem applies uniformly to the family of individually original leaves. No original recipe is used with a list beyond \(\R_1\), even when the local family has size in \(\R_2\setminus\R_1\).

All operations are given by fixed finite diagrams on representatives. At a fixed buffer, an internal list of errors has a largest absolute error in \(\eta\m\); multiplying it by any of the preceding counts remains in \(\eta\m\). This verifies the family, precision and telescoping requirements throughout.

\begin{corollary}[Exact order and distance]\label{cor:metric}
Define \(q\sim r\) if \(\Int|q-r|\in\m\), and put
\begin{equation}\label{eq:quotient-order}
 [q]\le[r]\quad\Longleftrightarrow\quad \Int(q-r)_+\in\m.
\end{equation}
The map \([q]\mapsto\Y_q\) is an order-reversing lattice isomorphism from \(\D_j(b)/{\sim}\) onto the closure in Theorem~\ref{thm:closure}. With
\begin{equation}\label{eq:distance-definition}
 \lat(A,B)=\len((A+B)/A)+\len((A+B)/B),
\end{equation}
one has
\begin{equation}\label{eq:metric}
 \lat(\Y_q,\Y_r)=h\Int|q-r|.
\end{equation}
The lattice equality is equality on the fixed label at micro precision.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:closure} gives \eqref{eq:metric} and shows that \eqref{eq:quotient-order} is equivalent to \(\Y_r\subseteq\Y_q\), since \(h/\eta\) is a positive unit and a flat of zero length is zero. Antisymmetry modulo \(\sim\), injectivity and surjectivity follow. Maxima and minima are well defined for supplied internal representative families:
\[
 |\max_iq_i-\max_ir_i|\le\sum_i|q_i-r_i|,\qquad
 |\min_iq_i-\min_ir_i|\le\sum_i|q_i-r_i|.
\]
Integrating and using the allowed error-summation rule proves independence of representatives. This assertion does not choose internal representatives from an arbitrary external family of equivalence classes. Triangle inequalities and positivity of the distance also follow from \eqref{eq:metric}.
\end{proof}

\begin{corollary}[Joint comparison of expressions]\label{cor:expressions}
Let \(E,F\) be internal meet and join expressions with all leaves in the same \(\D_j(b)\), nonempty nodes, uniform internal bounds, total node count in \(R\), and depth bounded by an ordinary integer. Define \(q_E,q_F\) by translating intersection into maximum and sum into minimum. Their actual values \(Y_E,Y_F\) satisfy
\begin{equation}\label{eq:joint}
 Y_E=\Y_{q_E},\qquad
 \len(X/Y_E)=h\Int q_E,\qquad
 \len((Y_E+Y_F)/Y_F)=h\Int(q_F-q_E)_+.
\end{equation}
\end{corollary}
\begin{proof}
Induct only on the ordinary depth, applying \eqref{eq:closure} simultaneously at each internal level. Then use \eqref{eq:single-length} and \eqref{eq:directed}. If the depth is at most a standard \(d_0\) and each branching count is at most \(n_0\in R\), the node count of each tree is bounded by \((1+n_0)^{d_0+1}\in R\). No induction over an unbounded internal recursion is involved.
\end{proof}

In particular, a nonempty \(\R_1\)-counted family of original inputs with uniform \(\R_1\) bounds remains in the original extended class and satisfies the same formulas. For ordinarily finite ordinary inputs the elementary minimum construction in Lemma~\ref{lem:admissibility} keeps the output ordinary. Mixing extended inputs guarantees only an extended output.

\section{An alternative proof by type localization}\label{sec:types}
We give a second proof of the realization and joint comparison statements. It uses the original witnesses and binary comparison, but not the full-or-zero graded sandwich of Section~\ref{sec:closure}. The additional input is the explicit internal order assertion in \cite[Proposition 13.6]{AI}.

\subsection{Disjoint slope types in the same flat}
Start with one or more ordinary bounded-depth internal expressions whose leaves are original \(A_d\subset P\), with allowed total count and uniform original formula bounds. Refine at every \(\sigma\)-endpoint of these leaves and of \(T\). The types are the resulting open intervals \(J\). The class attached to \(J\) consists of zero and the equivariant flat subquotients of actual original single-step quotients changing the whole of \(J\) at \(\sigma\), closed under isomorphism. The bases may differ. The class is closed under subquotients; no extension closure or shift stability is required. Distinct classes are disjoint by Lemma~\ref{lem:separation}.

The prefix flag of \(T\) with background \(b\) gives \(P\) an actual type flag. Type labels are assigned internally from the interval of each request. Include zero-length pieces and assign formal zero steps by their request labels. No categorical membership test is used to construct the list. For an original leaf, use the flag of \(d\vee P_t\). It gives
\begin{equation}\label{eq:type-length}
 \len_J(A_d)=h\mu(J)(T_J-d_J).
\end{equation}
Indeed the requests on \(J\) that change the divisor numerically are precisely \(k=d_J+1,\ldots,T_J\). Each gives a genuine step on \(J\) of length \(h\mu(J)\), possibly zero at our precision. For two original leaves, binary comparison and the prefix flag between \(d\) and \(d\vee e\) similarly give
\begin{equation}\label{eq:type-directed}
 \len_J((A_d+A_e)/A_e)=h\mu(J)(e_J-d_J)_+.
\end{equation}
These computations take place in the fixed arithmetic flat; they do not posit a formal grading on a profile lattice.

\subsection{Evaluation at each type}
Write \(A\subseteq_J B\) when \(\len_J((A+B)/B)=0\). The original localization theorem identifies this with inclusion in a Serre quotient, makes type lengths additive, and detects actual inclusion by all type tests. Crucially, it also proves that allowed internal sums and intersections remain suprema and infima for this local order. Its proof sums internal type-length errors; finite exactness of a Serre quotient alone would not imply this internal assertion.

Equation~\eqref{eq:type-directed} implies \(A_d\subseteq_J A_e\) whenever \(d_J\ge e_J\). Thus the original leaves form a chain locally at \(J\). If \(\mu(J)\) is tiny, different integer values can have the same local image; we never divide by \(\mu(J)\). For an expression \(E\), translate intersections into maxima and sums into minima to obtain \(q_E\). At a fixed \(J\), every node is locally equal to one original leaf attaining its numerical value. This follows by induction on the ordinary depth: at an intersection node select a child attaining the largest value, and use the internal infimum property; at a sum node use a smallest child and the supremum property. Ties are resolved by the first index in the internal table.

If the actual values of two expressions in \(P\) are \(A_E,A_F\), their local equality to such leaves, exactness and additivity give
\begin{align}
 \len_J(A_E)&=h\mu(J)(T_J-q_{E,J}),\label{eq:type-expression}\\
 \len_J((A_E+A_F)/A_F)
     &=h\mu(J)(q_{F,J}-q_{E,J})_+.\label{eq:type-joint}
\end{align}
Summing over the allowed type list gives \(\len(A_E)=h\Int(T-q_E)\) and the directed comparison. Subtracting this length from \(\len(X/Y_T)\) gives \(\len(X/Y_E)=h\Int q_E\), including the fixed background contribution. In particular, equal numerical profiles give actual equalities, since both directed quotients have zero total length. More generally equality is exactly zero integrated absolute difference at our precision.

Every \(q\in\D_j(b)\) is the maximum of its original lower witnesses, including \(b\). Define its lattice by the corresponding single internal intersection. The preceding expression calculation proves that this is independent of the representation and agrees with an original lattice when \(q\) is original. It also evaluates an internal maximum or minimum by composing one more layer of intersections or sums, proving \eqref{eq:closure} and \eqref{eq:joint}. The upper witnesses give the same lattice because their pointwise minimum is \(q\). Any antitone extension is trapped between these two original constructions, proving uniqueness. This completes the alternative proof.

\subsection{Counts in the localization argument}
Suppose an expression forest has \(N_0\in R\) leaves, each new profile having at most \(B_0\in R\) intervals. Replacing profiles by lower-witness intersections gives at most \(N_*=N_0(B_0+1)\) original leaves, each with a uniform \(\R_1\) piece bound \(D_0\), chosen also to bound \(T\). Pairwise maxima, if included for \eqref{eq:type-directed}, give at most \(N_*^2+N_*+2\) original inputs and add no endpoints. The common interval count is bounded by a fixed multiple of \((N_*+2)(D_0+2)\). A prefix flag has at most \(K_0\) times this count, together with the fixed background contribution. Products of flag lengths, internal type assignments, direct sums and the fixed number of diagram operations are all controlled in \(R\). Only ordinary bounded depth is used. This verifies the specific hypotheses of the original localization theorem for the actual family at hand.

\section{A strict auxiliary closure and its sharp obstruction}\label{sec:sharp}
In this section \(j=2\) and the exterior background is zero. We first give an actual quotient decomposition used in the construction. It is a consequence of the original disjoint-sum theorem and is also useful independently of the closure theorem.

For \(1\le a<c\le x^2\), the one-window profile has the basic lift
\begin{equation}\label{eq:window-lift}
 \phi_{(a,c)}(z)=\big[\min\{1/a-z,\ z-1/c\}\big]_+,
 \qquad \lceil\phi_{(a,c)}(1/u)\rceil=\one_{(a,c)}(u).
\end{equation}
Its two slopes and intercepts satisfy the original bounds uniformly; an empty endpoint window is omitted.

\begin{lemma}[The common-source window map]\label{lem:diagonal}
Let an original window \(F=\one_{(a,c)}\) at \(\sigma\) be partitioned into a uniformly internal allowed list of open intervals \(I_i\), and write \(W_i=\one_{I_i}\). The specified quotient maps from the same source induce an equivariant isomorphism
\begin{equation}\label{eq:diagonal}
 \theta:X/Y_F\xrightarrow{\ \sim\ }\bigoplus_i X/Y_{W_i}.
\end{equation}
\end{lemma}
\begin{proof}
Each component is the quotient map induced by \(Y_F\subseteq Y_{W_i}\), hence epic. Proposition 6.7 of \AI\ assembles the internal column. The target flats \(Q_i=X/Y_{W_i}\) are pairwise disjoint by Lemma~\ref{lem:separation}, including adjacent intervals. Put \(H=\im\theta\). By \cite[Lemma 13.7]{AI},
\[
 \pi_iH=H\cap Q_i,\qquad H=\bigoplus_i(H\cap Q_i).
\]
Componentwise surjectivity now gives \(H\cap Q_i=Q_i\), proving joint surjectivity. Only after this step do we compare lengths: both sides of \eqref{eq:diagonal} have length \(h\log(c/a)\), by internal telescoping. The flat kernel is zero. All maps preserve the common markings. Internal projection uniqueness, rather than an interpretation as arbitrary external tuples, is the universal property being used.
\end{proof}

\begin{theorem}[Sharp complexity obstruction]\label{thm:sharp}
Put
\begin{equation}\label{eq:alternating-data}
 r=\lfloor t_2\rfloor\in\R_2\setminus\R_1,\quad
 \delta=\frac{\log2}{2r},\quad a_i=\exp(i\delta),\quad
 W_i=\one_{(a_{i-1},a_i)},\quad 1\le i\le2r.
\end{equation}
All windows are at \(\sigma\). Let \(F=\one_{(1,2)}\) and \(w=\max_{i\ \mathrm{odd}}W_i\). Then one actual lattice satisfies
\begin{equation}\label{eq:alternating-realization}
 K_w:=\bigcap_{i\ \mathrm{odd}}Y_{W_i}
       =\Y_w
       =\sum_{i\ \mathrm{even}}Y_{F-W_i}.
\end{equation}
Every intersection input is one original basic window, and every sum input is the maximum of at most two original basic windows. For every internal integer \(0\le s\le r\), let \(\mathcal C_s\) be the profiles \(g\in\D_2(0)\) for which \(g\wedge F\) has positive support equal, up to the permitted endpoints, to a union of at most \(s\) intervals. Then
\begin{equation}\label{eq:sharp}
 \min_{g\in\mathcal C_s}\lat(K_w,\Y_g)=h(r-s)\delta.
\end{equation}
The minimum is attained by the indicator of any internally selected \(s\) odd windows. If \(s\in\R_1\), this candidate is original extended. For every original extended \(g\) with the same zero exterior background,
\begin{equation}\label{eq:strict-gap}
 \lat(K_w,Y_g)>h\log2/3.
\end{equation}
Thus the original slice is not closed under all auxiliary allowed internal intersections or sums.
\end{theorem}

\begin{proof}
The count \(2r\), its square and all required fixed products belong to \(\R_2\). Each window has the original two-term basic formula, with uniform ordinary list bounds. The pointwise maximum of the nonnegative Lipschitz lifts of the odd windows supplies an internal lift of \(w\), so \(w\in\D_2(0)\). Theorem~\ref{thm:closure} already identifies its lattice with the intersection in \eqref{eq:alternating-realization}. To exhibit the same actual object from its common source, apply Lemma~\ref{lem:diagonal}:
\[
 X/Y_F\simeq\bigoplus_{i=1}^{2r}Q_i,\qquad Q_i=X/Y_{W_i}.
\]
The object \(K_w/Y_F\) is the common kernel of the odd projections, hence is the direct sum of the even factors. For even \(i\), the actual subobject \(Y_{F-W_i}/Y_F\) projects to zero on every other factor because \(F-W_i\ge W_j\) for \(j\ne i\). Projection uniqueness places it inside \(Q_i\). Its length is \(h\delta=\len Q_i\), so that inclusion is equality. Internal grouping and the sum universal property now give the last equality in \eqref{eq:alternating-realization}. This establishes the equality by actual maps on the common source.

For any candidate put \(c=g\wedge F\). It is a zero-one profile and
\begin{equation}\label{eq:truncate}
 |w-g|=|w-c|+(g-c).
\end{equation}
Thus mass outside the window and excess multiplicity cannot decrease the distance, by Corollary~\ref{cor:metric}. In the coordinate \(t=\log u\), define the internal piecewise linear function
\begin{equation}\label{eq:primitive}
 B(t)=\int_0^t(2w(e^v)-1)\,dv,\qquad 0\le t\le\log2.
\end{equation}
It increases from \(0\) to \(\delta\) on an odd window and decreases to \(0\) on the next even window. Hence \(0\le B(t)\le\delta\), and the integral of \(2w-1\) over any interval is at most \(\delta\). If \(c\) has at most \(s\) support intervals,
\begin{equation}\label{eq:discrepancy}
 \int|w-c|\,d\log u
   =r\delta-\int_{\{c=1\}}(2w-1)\,d\log u
   \ge(r-s)\delta.
\end{equation}
Equations~\eqref{eq:metric}, \eqref{eq:truncate} and \eqref{eq:discrepancy} prove the lower bound. Any internal choice of \(s\) odd windows gives equality and is an allowed profile: the maximum of their window lifts is \(M\)-Lipschitz and their interval count is in \(\R_2\). The case \(s=0\) uses the zero profile. This proves the attained minimum.

For an original extended \(g\), the positive support of \(g\wedge F\) has some count \(s'\in\R_1\). Since \(r=\lfloor\exp((\log x)^2)\rfloor\), one has \(s'/r<1/3\). Consequently \((r-s')\delta>\log2/3\), proving \eqref{eq:strict-gap}. The same bound persists in the residue field: its gap from \(\log2/3\) is bounded below by a positive standard constant for sufficiently large \(x\).
\end{proof}

\begin{remark}\label{rem:sharp-boundary}
The support count in Theorem~\ref{thm:sharp} is a condition on the supplied profile representative. The corresponding set of lattices consists of those admitting at least one such representative; optimization over this image gives the same minimum. It is not asserted to be invariant under arbitrary zero-distance modifications. For \(s\in\R_2\setminus\R_1\), every original extended candidate has some \(s'\in\R_1\), and \((s-s')\delta\) is positive at auxiliary precision. Indeed \(s-s'\) is a positive internal integer, while the inverse of \((s-s')/r\) is at most \(r\in\R_2\). Thus no original candidate attains the enlarged-class value for such \(s\); no assertion about an unattained infimum in that smaller class is needed. Similarly, for \(s>0\), the quantity \(s/r\) can be smaller than every positive standard real while remaining nonzero modulo \(\m_2\). The exact correction \(s\delta\) in \eqref{eq:sharp} must be retained.
\end{remark}

The nonrepresentation conclusion concerns the fixed-background slice. For any other fixed original background \(b\), adjoining it to every profile gives the same strict bound against original candidates with that background, since their other components cancel in the distance. This does not exclude representations with a different exterior background.

\section{The maximal common subquotient at one request level}\label{sec:capacity}
\begin{lemma}[Canonical comparison of equal-level pieces]\label{lem:same-level}
Fix the exterior background off \(\sigma\). Suppose \(a_0\to a_1\) and \(b_0\to b_1\) are original legal steps on the same interval \(I\), both raising multiplicity from \(k\) to \(k+1\). Their bases at \(\sigma\) outside \(I\) may differ. The two actual quotients have canonical equivariant isomorphisms, compatible for triples.
\end{lemma}
\begin{proof}
Set \(u_i=a_i\vee b_i\). This gives a legal original step on \(I\) at the same level, and pointwise
\begin{equation}\label{eq:level-identities}
 u_0\vee a_1=u_1,\qquad u_0\wedge a_1=a_0.
\end{equation}
Inside \(I\) these identities use the common starting multiplicity; outside \(I\) use \(a_1=a_0\) and \(b_1=b_0\). Proposition~\ref{prop:binary} computes the kernel and image of the inclusion-induced map
\begin{equation}\label{eq:canonical-map}
 Y_{u_0}/Y_{u_1}\longrightarrow Y_{a_0}/Y_{a_1}.
\end{equation}
The kernel is zero because \(Y_{u_0}\cap Y_{a_1}=Y_{u_1}\), and the map is onto because \(Y_{u_0}+Y_{a_1}=Y_{a_0}\). The same holds for the \(b\)-piece. Comparing through \(u\) gives the claimed isomorphism. For three steps, take their common maximum. All maps from it to the pairwise maxima and to the original steps are induced by inclusions and commute. Hence the pairwise comparisons satisfy the cocycle identity. Their scalar compatibility follows from the naturality verified in Lemma~\ref{lem:separation}.
\end{proof}

\begin{theorem}[Attained common-subquotient capacity]\label{thm:capacity}
Let \((a_{i,0}\to a_{i,1})_{i\in S}\) be a nonempty internal family of original legal single steps, with uniform original formula bounds and allowed count \(|S|\in R\). Assume a common exterior background, a fixed embedding \(\sigma\), and a common starting multiplicity \(k\) on their respective open intervals \(I_i\). Put \(Q_i=Y_{a_{i,0}}/Y_{a_{i,1}}\) and \(J=\bigcap_iI_i\). If \(J\ne\varnothing\), cutting any member to \(J\) gives a flat \(Q_J\), independent up to the canonical equivariant comparisons of Lemma~\ref{lem:same-level}. If \(J=\varnothing\), put \(Q_J=0\). Then, as classes of isomorphism classes,
\begin{equation}\label{eq:common-classes}
 \bigcap_{i\in S}\Subq(Q_i)=\Subq(Q_J),
\end{equation}
where \(\Subq\) denotes equivariant flat subquotient isomorphism classes. In particular,
\begin{equation}\label{eq:capacity}
 \max\{\len D:[D]\in\Subq(Q_i)\text{ for all }i\}
       =h\int_Jd\log u,
\end{equation}
and the maximum is attained by \(Q_J\). An empty intersection, or zero logarithmic width at the current precision, gives the zero object.
\end{theorem}
\begin{proof}
Internal finiteness gives a member with largest left endpoint and one with smallest right endpoint. Their intersection is \(J\). If these are different members, Lemma~\ref{lem:overlap} shows that any common flat subquotient is a subquotient of their overlap piece. If \(J\) is empty the subquotient is zero. If the same member attains both extremes, its interval is already \(J\), and the assertion is immediate.

Assume henceforth that \(J\) is nonempty. Each original step can be cut at the endpoints of \(J\), using at most three pieces. On \(J\) the starting multiplicity remains \(k\). Lemma~\ref{lem:same-level} identifies all these actual pieces canonically, so any subquotient of \(Q_J\) is a subquotient of every \(Q_i\). This proves both inclusions in \eqref{eq:common-classes}. The original single-step length formula gives \eqref{eq:capacity}. Strict positivity handles zero length.

For internal uniformity, fix one representative piece and compare every other piece with it using a binary maximum. There is no need to take the maximum of the entire family of base divisors, which could exceed the original formula class. Cuts, binary maxima and inclusion graphs have uniform original bounds. Their inverse isomorphisms are represented by transposed graphs, so the comparisons form an internal family. All counts are fixed multiples of \(|S|\) or fixed finite products thereof and are allowed.
\end{proof}

The canonical object maximizes length and determines all common subquotient classes. It does not supply a unique embedding map for every such subquotient. The common starting multiplicity and fixed exterior background are hypotheses of the canonical comparison. Separation and the overlap upper bound in Lemmas~\ref{lem:separation} and~\ref{lem:overlap} allow these data to differ independently.

\section{Scope of the realization}\label{sec:scope}
The closure theorem is local in three precise senses. All lattices belong to one marked system at one active place; only one embedding varies; and all equalities use the original micro error group. The class is closed under families supplied with internal data, uniform bounds and the allowed count. We make no assertion of completeness for arbitrary external families. The bounded-depth expression statement does not introduce unbounded internal recursion. In particular, the construction of an auxiliary profile does not assert that its full \(\R_2\)-sized list is a legal root realization recipe.

The arithmetic content of the strict example is the actual identity \eqref{eq:alternating-realization} and the positive separation from every original same-background lattice. The elementary oscillation estimate \eqref{eq:discrepancy} supplies the numerical sharp value once realization has been proved. Likewise, the valuation-distance identity is a consequence of the actual comparison theorem, rather than a new abstract theory of lattice valuations. The capacity theorem depends on the same-level inclusion diagram \eqref{eq:canonical-map}, beyond a comparison of single lengths.

All results are deductions from the explicitly cited theorems of \AI; the foundational theory of that paper is not reproved here. No comparison at different embeddings, at wild places or between different packs is asserted. Within the fixed slice, the witness construction describes every profile in the allowed closure and the alternating example gives a sharp obstruction to representing that closure by the original divisor class.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.

\end{document}